\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\providecommand{\E}{\mathbb{E}}
\providecommand{\F}{\mathbb{F}}
\providecommand{\N}{\mathbb{N}}
\DeclareMathOperator{\Cay}{Cay}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PSp}{PSp}
\DeclareMathOperator{\PSU}{PSU}
\providecommand{\POmega}{\mathrm{P}\Omega}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\diam}{diam}
\providecommand{\Had}{\mathrm{Had}}

\newtheorem{theorem}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{corollary}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[thm]{Remark}
\newtheorem{question}[thm]{Question}

\title[Hadamard Poincar\'e inequalities for explicit expanders]{Nearly optimal Hadamard Poincar\'e inequalities for explicit bounded-degree expanders}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
Wang and Wu proved that there are no Hadamard expanders: a single separable Hadamard space $X$ satisfies $\gamma(G,X)\ge c\log n/\log(2d)$ for every $d$-regular graph $G$ on $n$ vertices, where $\gamma(G,X)$ is the Poincar\'e constant of $G$ with respect to $X$. We show that this bound is attained, up to a factor $\log\log n$, by explicit bounded-degree expanders. For Kassabov's bounded-degree expanders on the symmetric groups, with one transposition added to the generating set, $\gamma(G,X)\le C\log n\log\log n$ for every CAT(0) space $X$. For the groups $\PSL_m(\F_p)$, $p$ a fixed prime, with suitable bounded generating sets we obtain $C_p\log n(\log\log n)^2$, using a torus version of Enflo's inequality. The matching lower bound is that of Wang and Wu; our upper bounds do not depend on it. By contrast, expanders of logarithmic girth and, with high probability, random regular graphs have Poincar\'e constants of order $\log^2n$ with respect to suitable Hadamard spaces. The proof applies Enflo's cube inequality, valid in every CAT(0) space, to cubes spanned by commuting involutions in a Cayley graph. As a consequence, every coarse embedding of the symmetric-group expanders into a CAT(0) space has compression exponent at most $1/2$ (Corollary~\ref{cor:compression}). The method applies to all finite simple classical groups of unbounded rank over a fixed finite field. For groups of bounded rank the order of the Poincar\'e constant depends on the generating set: on $\SL_k(\F_{p^M})$, adding one pair of diagonal matrices to the reductions of a fixed generating set of $\SL_k(\F_p[t])$ lowers it from order $\log^2n$ to $O((\log n)^{3/2})$, and adding more pairs brings the exponent arbitrarily close to $1$.
\end{abstract}

\maketitle

\section{Introduction}

Let $G=(V,E)$ be a finite connected graph and $(X,d)$ a metric space. The \emph{Poincar\'e constant} $\gamma(G,X)$ is the least $\gamma$ such that every map $f\colon V\to X$ satisfies
\begin{equation}\label{eq:poincare}
\frac1{|V|^2}\sum_{u,v\in V}d(f(u),f(v))^2\;\le\;\frac{\gamma}{|E|}\sum_{\{u,v\}\in E}d(f(u),f(v))^2 .
\end{equation}
For a regular graph $G$, $\gamma(G,\mathbb R)$ is the reciprocal of the spectral gap of the normalized Laplacian, and a sequence of bounded-degree regular graphs with $|V|\to\infty$ is an expander family exactly when $\gamma(G,\mathbb R)$ stays bounded. Moreover $\gamma(G,H)=\gamma(G,\mathbb R)$ for every graph $G$ and every Hilbert space $H$. Write $\gamma_\Had(G)$ for the supremum of $\gamma(G,X)$ over all Hadamard spaces, that is, complete CAT(0) spaces; since the completion of a CAT(0) space is Hadamard, this is also the supremum over all CAT(0) spaces. Whether there are \emph{Hadamard expanders}, bounded-degree families along which $\gamma(G,X)$ stays bounded for every Hadamard space $X$, is a well-known open problem, recorded in \cite[Question~19]{EMN19} and \cite[Question~4.17]{EMN25}; see also \cite{MN15}. Wang and Wu answered this negatively, in the following quantitative form.

\begin{thm}[Wang--Wu {\cite[Theorem~1.1]{WW26}}]\label{thm:WW}
There are a separable Hadamard space $X$ and a constant $c>0$ such that every $d$-regular graph $G$ on $n\ge2$ vertices satisfies $\gamma(G,X)\ge c\log n/\log(2d)$.
\end{thm}

In the other direction, $\gamma_\Had(G)\le |S|\diam(G)^2$ for every Cayley graph $G=\Cay(\Gamma,S)$ (Lemma~\ref{lem:words}), and the diameter of a bounded-degree expander on $n$ vertices is of order $\log n$; for arbitrary bounded-degree expanders, Bourgain's embedding theorem~\cite{Bou85} gives $\gamma(G,X)\le O(\log^2n)\,\gamma(G,\mathbb R)$ for every metric space $X$. So $\gamma_\Had$ of a bounded-degree expander family lies between $\log n$ and $\log^2n$. The upper end is attained. The cone construction of Gromov~\cite{Gro03} and Kondo~\cite{Kon12} embeds certain expanders of large girth into a Hadamard space with bounded distortion, which gives $\gamma_\Had\gtrsim\log^2n$ for expanders of girth $\gtrsim\log n$ (see \cite[\S1.4]{WW26}): with edges rescaled to length $2\pi/\mathrm{girth}(G)$ the metric graph is CAT(1), its Euclidean cone is CAT(0) \cite[Theorem~II.3.14]{BH99}, the vertices placed on the sphere of radius $\mathrm{girth}(G)/2\pi$ have distortion $O(1)$ when $\diam(G)\lesssim\mathrm{girth}(G)$, and the cones of a whole family can be glued at their apexes \cite[Theorem~II.11.1]{BH99}. Mendel and Naor~\cite[Theorem~1.1]{MN15} constructed a Hadamard space with respect to which random regular graphs have Poincar\'e constant $\gtrsim\log^2n$ with high probability. For Cayley graphs of $\SL_k(\F_p[t]/(f))$ with $k\ge3$ fixed, $f$ irreducible and $\deg f\to\infty$, with respect to the images of a fixed finite generating set of $\SL_k(\F_p[t])$, the order is again $\log^2n$ \cite[Theorem~G]{Tom26}. Wang and Wu point out that the choice of the family matters even for a fixed space \cite[\S1.4]{WW26}; for the expanders on $\SL_{3k}(\F_p)$ built by Kassabov's method in \cite[Corollary~6.3]{Tom26}, the true order of $\gamma_\Had$ is stated there as unknown.

Bounded-degree expanders with $\gamma_\Had=o(\log^2n)$ can be obtained by combining known results, along the route proposed in \cite[\S2.7]{EMN19} for the construction of Hadamard expanders. Let $V_t\le\F_2^t$ be subspaces such that $V_t^\perp$ is an asymptotically good code whose nonzero weights are at least $\delta t$, as in~\cite{KN06}. The quotient cubes $\Cay(\F_2^t/V_t,\{e_1,\dots,e_t\})$ are expanders of degree $t$, since their nontrivial eigenvalues are $1-2|c|/t\le1-2\delta$ with $0\ne c\in V_t^\perp$, and they satisfy $\gamma_\Had\le t/2$ by Enflo's inequality; this bound, and the abelian case of Lemma~\ref{lem:cube} below, are in \cite[\S6.3]{Tom26}. (Question~22 of \cite{EMN19} asks whether these graphs have $\gamma(\cdot,X)=O(1)$ for every CAT(0) space $X$; by \cite[Corollary~6.8]{Tom26} the bound $t/2$ is sharp up to a constant for some such codes.) The zigzag product of Reingold, Vadhan and Wigderson~\cite{RVW02} satisfies the sub-multiplicativity $\gamma_+(G\textcircled{z}H,K)\le\gamma_+(G,K)\,\gamma_+(H,K)^2$ for every kernel $K$, in particular for $K=d_X^2$ with $X$ any metric space, where $\gamma_+$ is the two-list Poincar\'e constant \cite[Theorem~1.3]{MN14}; see also \cite{MN13,MN15}. By \cite[Lemma~2.6]{MN14}, a $t$-regular graph on $2M$ vertices yields a $4t$-regular graph $G'$ on $M$ vertices with $\gamma_+(G',d_X^2)\le8\gamma(G,d_X^2)$. Apply this to the quotient cube, and also to a bounded-degree expander on $8t$ vertices, for which $\gamma(\cdot,X)=O(\log^2t)$ by Bourgain's theorem, to obtain a bounded-degree graph $H$ on $4t$ vertices. Then $G'\textcircled{z}H$ are bounded-degree expanders on $n$ vertices with $\gamma_\Had=O(\log n\,(\log\log n)^4)$. As long as the first factor is controlled through Enflo's bound $t/2$, Theorem~\ref{thm:WW} applied to the second factor shows that this route cannot give better than $\log n\,(\log\log n)^2$. At unbounded degree $d\asymp\log n$ the quotient cubes themselves already show that Theorem~\ref{thm:WW} is sharp up to a factor $\log\log n$. We show that the same holds at bounded degree, for explicit Cayley graphs of symmetric groups; Lemma~\ref{lem:cube} below is the non-abelian extension of the quotient-cube bound.

\begin{theorem}\label{thm:A}
There are $D\in\N$ and $C<\infty$ such that for every $m\ge3$ the symmetric group $\Sym(m)$ has a symmetric generating set $S_m$ with $|S_m|\le D$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Cayley graphs $\Cay(\Sym(m),S_m)$ form an expander family.
\item For every CAT(0) space $X$, writing $N=m!$ for the number of vertices,
\[
\gamma\bigl(\Cay(\Sym(m),S_m),X\bigr)\;\le\;C\,m\log^2m\;\le\;C'\log N\,\log\log N .
\]
\end{enumerate}
One may take $S_m$ to be Kassabov's expanding generating set of $\Sym(m)$~\cite{Kas07sym}, symmetrized, together with the transposition $(1\,2)$.
\end{theorem}

Combined with Theorem~\ref{thm:WW}, these graphs satisfy $c'\log N\le\gamma_\Had\le C'\log N\log\log N$. The upper bounds in Theorems~\ref{thm:A} and~\ref{thm:B} below do not use Theorem~\ref{thm:WW}. For the class of all metric spaces satisfying the quadrilateral inequality~\eqref{eq:Q} below, a two-sided bound of the same shape holds unconditionally (Corollary~\ref{cor:Qclass}). With a torus version of Enflo's inequality (Lemma~\ref{lem:torus}), the method also applies to the groups $\PSL_m(\F_p)$ for every fixed prime $p$.

\begin{theorem}\label{thm:B}
There are $D'\in\N$ and $C,C'<\infty$ such that for every prime $p$ and every $m\ge3$ the group $\PSL_m(\F_p)$ has a symmetric generating set $S'_m$ with $|S'_m|\le D'$, such that the Cayley graphs $\Cay(\PSL_m(\F_p),S'_m)$ form an expander family and, for every CAT(0) space $X$, with $N=|\PSL_m(\F_p)|$ (an explicit choice of $S'_m$ is given in Section~\ref{sec:SL}),
\[
\gamma\bigl(\Cay(\PSL_m(\F_p),S'_m),X\bigr)\;\le\;C\,\frac{(p-1)^4}{p}\,m^2\log^2m\;\le\;C'\,\frac{(p-1)^4}{p\log p}\,\log N\,(\log\log N)^2 .
\]
For $p=2$ the group is $\SL_m(\F_2)$.
\end{theorem}

The same holds for all classical groups over a fixed finite field.

\begin{theorem}\label{thm:C}
Let $q$ be a prime power. There are $D_q\in\N$ and $C_q,C'_q<\infty$ such that every finite simple classical group $G$ over $\F_q$ of (relative) rank $r\ge4$, that is, $\PSL_{r+1}(q)$, $\PSp_{2r}(q)$, $\POmega_{2r+1}(q)$, $\POmega^+_{2r}(q)$, $\PSU_{2r}(q)$, $\PSU_{2r+1}(q)$ or $\POmega^-_{2r+2}(q)$, has a symmetric generating set $S$ with $|S|\le D_q$ such that these Cayley graphs form an expander family and, for every CAT(0) space $X$, with $N=|G|$,
\[
\gamma\bigl(\Cay(G,S),X\bigr)\le C_q\,r^2\log^2r\le C'_q\log N\,(\log\log N)^2 .
\]
\end{theorem}

The finite simple groups of unbounded rank are the alternating groups and the classical groups. By Theorems~\ref{thm:A} and~\ref{thm:C} and Remark~\ref{rem:alt}, the alternating groups, and the classical groups over each fixed $\F_q$, have bounded expanding generating sets for which Theorem~\ref{thm:WW} is sharp up to a factor $(\log\log N)^2$. For groups of bounded rank, the order of $\gamma_\Had$ depends on the generating set.

\begin{theorem}\label{thm:D}
Let $p$ be a prime, $k\ge3$ and $d\ge1$, and let $R$ be a finite symmetric generating set of $\SL_k(\F_p[t])$. For $f\in\F_p[t]$ irreducible of degree $M\ge2$, let $R_f$ be the image of $R$ in $\SL_k(\F_p[t]/(f))$, let $\bar t$ be the class of $t$, put $b=\lceil M^{1/(d+1)}\rceil$, and let
\[
S_f=R_f\cup\{h_l^{\pm1}:1\le l\le d\},\qquad h_l=\mathrm{diag}\bigl(\bar t^{\,b^l},\bar t^{\,-b^l},1,\dots,1\bigr).
\]
The Cayley graphs of $\SL_k(\F_p[t]/(f))$ with respect to $R_f$, and with respect to $S_f$, form expander families. Let $N=|\SL_k(\F_p[t]/(f))|$. There are $c,C>0$, depending only on $p$, $k$, $d$ and $R$, such that
\[
\gamma_\Had\bigl(\Cay(\SL_k(\F_p[t]/(f)),R_f)\bigr)\ge c\log^2N
\]
and, for every CAT(0) space $X$,
\[
\gamma\bigl(\Cay(\SL_k(\F_p[t]/(f)),S_f),X\bigr)\le C(\log N)^{1+1/(d+1)} .
\]
\end{theorem}

The lower bound is \cite[Theorem~6.5]{Tom26}. It concerns the reductions of a fixed finite generating set of $\SL_k(\F_p[t])$, while the added diagonal matrices vary with $f$. Hence the growth order of $\gamma_\Had$ is not determined by the groups, even for two bounded-degree expanding generating sets one of which contains the other: one added pair of diagonal matrices lowers it from order $\log^2N$ to $O((\log N)^{3/2})$. The true order for $S_f$ is not known. By Proposition~\ref{prop:E}, the exponent $1+1/(d+1)$ is exactly what the method of this paper gives for $S_f$. Moreover, for $\SL_k(\F_{p^M})$ with $k$ and $p$ fixed, and more generally for matrix groups of fixed dimension over $\F_{p^M}$, the method cannot reach $(\log N)^{1+o(1)}$ with generating sets of bounded size.

All these results follow from a criterion for Cayley graphs, Theorem~\ref{thm:criterion}, and its version for tori, Theorem~\ref{thm:criterion-p}. The only property of the target that we use is the quadrilateral inequality~\eqref{eq:Q} below, through Enflo's inequality for maps of the discrete cube~\cite{Enf69}. If $c_1,\dots,c_t$ are pairwise commuting involutions in a group $\Gamma$, the elements $c_1^{\varepsilon_1}\cdots c_t^{\varepsilon_t}$, $\varepsilon\in\{0,1\}^t$, form a cube whose antipodal pairs all differ by the same element $c_1\cdots c_t$. Enflo's inequality then bounds the average squared displacement under $c_1\cdots c_t$ by the sum of the displacements under the $c_s$, with no loss in~$t$. In $\Sym(m)$ every element is a product of two such products of disjoint transpositions, and a bounded expanding generating set that contains a transposition makes every transposition a word of length $O(\log m)$. For odd $p$, commuting root elements of $\SL_m(\F_p)$ generate tori $(\mathbb Z/p)^t$ rather than cubes, and Lemma~\ref{lem:torus} extends Enflo's inequality to them with a constant independent of $t$.

Recall~\cite{GK04} that the \emph{compression exponent} of a family of graphs $(G_m)$ in a metric space $X$ is the supremum of those $\alpha$ for which there are maps $F_m\colon G_m\to X$ and constants $A,B>0$ with $A\,d(x,y)^\alpha-B\le d(F_m(x),F_m(y))\le B\,d(x,y)+B$ for all $m$ and all vertices $x,y$ of $G_m$; equivalently, one may place the $G_m$ at mutual distances tending to infinity in $\bigsqcup_mG_m$ and consider coarse embeddings of this space.

\begin{corollary}\label{cor:compression}
Let $G_m=\Cay(\Sym(m),S_m)$ be as in Theorem~\ref{thm:A}, let $X$ be a CAT(0) space, and let $F_m\colon G_m\to X$ be maps with $\rho_-(d(x,y))\le d(F_m(x),F_m(y))\le \rho_+(d(x,y))$ for all $m$ and all vertices $x,y$, where $\rho_-$ is nondecreasing. Then $\rho_-(t)\le C\rho_+(1)\sqrt{t\log t}$ for all $t\ge2$. In particular every coarse embedding of $\bigsqcup_mG_m$ into a CAT(0) space has compression exponent at most $1/2$.
\end{corollary}

Similarly, every $1$-Lipschitz map of $G_m$ into a CAT(0) space has $L^1$ and $L^2$ average distortion $\gtrsim\sqrt{\log N/\log\log N}$ (Remark~\ref{rem:distortion}). Whether these graphs admit a coarse embedding into some CAT(0) space at all is not decided by our bounds; this is an instance of the second part of \cite[Question~19]{EMN19} and of \cite[Question~9]{EMN19}, which asks for a bounded-geometry metric space that does not coarsely embed into any CAT(0) space.

The remaining factor $\log\log N$ in Theorem~\ref{thm:A} is a limit of the method (Remark~\ref{rem:limit}), and arguments that use only the quadrilateral inequality cannot go below the average distance, which is of order $\log N$ (Remark~\ref{rem:snowflake}). We list open questions in Section~\ref{sec:questions}. The ancillary file \texttt{EnfloCube.lean} contains a Lean formalization of the derivation of~\eqref{eq:Q} from the CN inequality in Section~2.2, of the inequalities in Lemma~\ref{lem:words}, of Lemmas~\ref{lem:enflo} and~\ref{lem:cube}, and of the inequality $\E_{u,v}d(\varphi(u),\varphi(v))^2\le|S|\,\ell^2T^2\,\E_{\sigma\in S}\mathcal E_\varphi(\sigma)$ proved for Theorem~\ref{thm:criterion}; the identification~\eqref{eq:gammaCayley} with Poincar\'e constants (hence also the last assertion of Lemma~\ref{lem:words}, the bound on $\gamma$), Lemma~\ref{lem:torus} and the applications are not formalized.

\section{Preliminaries}

\subsection{Poincar\'e constants of Cayley graphs}
Let $\Gamma$ be a finite group and $S=S^{-1}$ a generating set not containing the identity. The Cayley graph $\Cay(\Gamma,S)$ has vertex set $\Gamma$ and an edge $\{y,y\sigma\}$ for every $y\in\Gamma$ and $\sigma\in S$; it is $|S|$-regular. For $\varphi\colon\Gamma\to X$ and $w\in\Gamma$ put
\[
\mathcal E(w)=\mathcal E_\varphi(w):=\E_{y\in\Gamma}\,d\bigl(\varphi(y),\varphi(yw)\bigr)^2 ,
\]
with $y$ uniform. Every edge $\{y,y\sigma\}$ arises from exactly two pairs $(y,\sigma)$ and $(y\sigma,\sigma^{-1})$ in $\Gamma\times S$, so the average over edges in~\eqref{eq:poincare} equals $\varepsilon(\varphi):=\E_{\sigma\in S}\mathcal E(\sigma)$, with $\sigma$ uniform in $S$. Since $(y,yg)$ is a uniform pair when $y$ and $g$ are independent and uniform, the left side of~\eqref{eq:poincare} equals $\E_{g\in\Gamma}\mathcal E(g)$. Hence
\begin{equation}\label{eq:gammaCayley}
\gamma(\Cay(\Gamma,S),X)=\sup_\varphi\frac{\E_{g\in\Gamma}\mathcal E_\varphi(g)}{\varepsilon(\varphi)}.
\end{equation}
We also use $\mathcal E_S:=\max_{\sigma\in S}\mathcal E(\sigma)\le|S|\,\varepsilon(\varphi)$.

\begin{lemma}\label{lem:words}
If $w=\sigma_1\cdots\sigma_\ell$ with $\sigma_i\in S$, then $\mathcal E(w)\le\ell\sum_{i=1}^\ell\mathcal E(\sigma_i)\le\ell^2\mathcal E_S$. In particular $\gamma(\Cay(\Gamma,S),X)\le|S|\diam(\Cay(\Gamma,S))^2$ for every metric space $X$.
\end{lemma}

\begin{proof}
By the triangle inequality along $y,y\sigma_1,y\sigma_1\sigma_2,\dots,yw$ and the Cauchy--Schwarz inequality, $d(\varphi(y),\varphi(yw))^2\le\ell\sum_i d(\varphi(y\sigma_1\cdots\sigma_{i-1}),\varphi(y\sigma_1\cdots\sigma_i))^2$. Average over $y$; for each $i$ the map $y\mapsto y\sigma_1\cdots\sigma_{i-1}$ is a bijection of $\Gamma$. The last assertion follows from~\eqref{eq:gammaCayley}.
\end{proof}

\subsection{The quadrilateral inequality and Enflo's inequality}
A metric space $X$ satisfies the \emph{quadrilateral inequality} if
\begin{equation}\label{eq:Q}
d(x_1,x_3)^2+d(x_2,x_4)^2\le d(x_1,x_2)^2+d(x_2,x_3)^2+d(x_3,x_4)^2+d(x_4,x_1)^2
\end{equation}
for all $x_1,x_2,x_3,x_4\in X$. Every CAT(0) space, complete or not, satisfies~\eqref{eq:Q}. Indeed, let $x_0$ be the midpoint of a geodesic from $x_1$ to $x_3$. The CN inequality $d(z,x_0)^2\le\frac12d(z,x_1)^2+\frac12d(z,x_3)^2-\frac14d(x_1,x_3)^2$ \cite[Exercise~II.1.9(1)]{BH99}, applied to $z=x_2$ and $z=x_4$, and the inequality $d(x_2,x_4)^2\le2d(x_2,x_0)^2+2d(x_0,x_4)^2$ add up to~\eqref{eq:Q} (this argument is also given in \cite[Remark~5.11]{Tom26}). Conversely, a geodesic space satisfying~\eqref{eq:Q} is CAT(0) \cite{BN08,Sat09}; we do not need this.

\begin{lemma}[Enflo~\cite{Enf69}]\label{lem:enflo}
Let $X$ satisfy~\eqref{eq:Q}, let $t\ge1$, and let $\psi\colon\{0,1\}^t\to X$. Write $\bar\varepsilon$ for the antipode of $\varepsilon$ and $\varepsilon\oplus e_s$ for $\varepsilon$ with the $s$-th coordinate changed. Then
\[
\sum_{\varepsilon\in\{0,1\}^t}d\bigl(\psi(\varepsilon),\psi(\bar\varepsilon)\bigr)^2\;\le\;\sum_{\varepsilon\in\{0,1\}^t}\sum_{s=1}^t d\bigl(\psi(\varepsilon),\psi(\varepsilon\oplus e_s)\bigr)^2 .
\]
\end{lemma}

CAT(0) spaces have Enflo type~$2$ \cite[Table~1]{EMN19}, \cite[Remark~4.1]{Nao14}; the version with constant~$1$ stated here is Enflo's induction, which we include for completeness.

\begin{proof}
For $t=1$ both sides equal $2d(\psi(0),\psi(1))^2$. Let $t\ge2$ and write $\varepsilon=(\varepsilon',b)$ with $\varepsilon'\in\{0,1\}^{t-1}$ and $b\in\{0,1\}$. For each $\varepsilon'$ apply~\eqref{eq:Q} to $x_1=\psi(\varepsilon',0)$, $x_2=\psi(\varepsilon',1)$, $x_3=\psi(\bar\varepsilon',1)$, $x_4=\psi(\bar\varepsilon',0)$, and sum over $\varepsilon'$. On the left we obtain $\sum_\varepsilon d(\psi(\varepsilon),\psi(\bar\varepsilon))^2$. On the right, the terms $d(x_1,x_2)^2$ and $d(x_3,x_4)^2$ give $\sum_\varepsilon d(\psi(\varepsilon),\psi(\varepsilon\oplus e_t))^2$, after the substitution $\varepsilon'\mapsto\bar\varepsilon'$ in the second. The terms $d(x_2,x_3)^2$ and $d(x_4,x_1)^2$ give $\sum_{b}\sum_{\varepsilon'}d(\psi(\varepsilon',b),\psi(\bar\varepsilon',b))^2$. By induction applied to $\psi(\cdot,b)$ this is at most $\sum_\varepsilon\sum_{s<t}d(\psi(\varepsilon),\psi(\varepsilon\oplus e_s))^2$.
\end{proof}

\section{Cubes of commuting involutions}

\begin{lemma}\label{lem:cube}
Let $X$ satisfy~\eqref{eq:Q} and let $c_1,\dots,c_t\in\Gamma$ be pairwise commuting involutions. Then for every $\varphi\colon\Gamma\to X$,
\[
\mathcal E_\varphi(c_1c_2\cdots c_t)\le\sum_{s=1}^t\mathcal E_\varphi(c_s).
\]
\end{lemma}

\begin{proof}
Put $a=c_1\cdots c_t$ and $c^\varepsilon=c_1^{\varepsilon_1}\cdots c_t^{\varepsilon_t}$ for $\varepsilon\in\{0,1\}^t$; the order of the factors is irrelevant. Since the $c_s$ commute and $c_s^2=1$, we have $c^{\varepsilon\oplus e_s}=c^\varepsilon c_s$ and $c^{\bar\varepsilon}=c^\varepsilon a$, because $c_s^{1-\varepsilon_s}=c_s^{\varepsilon_s}c_s$. For $x\in\Gamma$ apply Lemma~\ref{lem:enflo} to $\psi_x(\varepsilon)=\varphi(xc^\varepsilon)$:
\[
\sum_\varepsilon d\bigl(\varphi(xc^\varepsilon),\varphi(xc^\varepsilon a)\bigr)^2\le\sum_\varepsilon\sum_sd\bigl(\varphi(xc^\varepsilon),\varphi(xc^\varepsilon c_s)\bigr)^2 .
\]
Sum over $x\in\Gamma$. For each fixed $\varepsilon$, $y=xc^\varepsilon$ runs over $\Gamma$ once, so the inequality becomes $2^t\sum_yd(\varphi(y),\varphi(ya))^2\le2^t\sum_s\sum_yd(\varphi(y),\varphi(yc_s))^2$.
\end{proof}

The $c_s$ need not be distinct or belong to $S$.

\begin{thm}\label{thm:criterion}
Let $\Gamma$ be a finite group with a symmetric generating set $S$, and let $\ell\ge1$ and $T>0$. Suppose that every $g\in\Gamma$ can be written as $g=a_1a_2\cdots a_k$, where each $a_j$ is a product of $t_j$ pairwise commuting involutions of $S$-word length at most $\ell$, and $\sum_j\sqrt{t_j}\le T$; the factorization may depend on $g$. Then every metric space $X$ satisfying~\eqref{eq:Q}, in particular every CAT(0) space, satisfies
\[
\gamma(\Cay(\Gamma,S),X)\le|S|\,\ell^2\,T^2 .
\]
\end{thm}

\begin{proof}
Fix $\varphi$, an element $g$ and such a factorization, and discard the factors with $t_j=0$. Put $\delta_j(y)=d(\varphi(ya_1\cdots a_{j-1}),\varphi(ya_1\cdots a_j))$. By the triangle inequality and the Cauchy--Schwarz inequality with weights $\sqrt{t_j}$,
\[
d(\varphi(y),\varphi(yg))^2\le\Bigl(\sum_j\delta_j(y)\Bigr)^2\le\Bigl(\sum_j\sqrt{t_j}\Bigr)\sum_j\frac{\delta_j(y)^2}{\sqrt{t_j}} .
\]
Since right multiplication by $a_1\cdots a_{j-1}$ is a bijection of $\Gamma$, $\E_y\delta_j(y)^2=\mathcal E(a_j)$, and $\mathcal E(a_j)\le t_j\ell^2\mathcal E_S$ by Lemmas~\ref{lem:cube} and~\ref{lem:words}. Therefore $\mathcal E(g)\le(\sum_j\sqrt{t_j})^2\ell^2\mathcal E_S\le T^2\ell^2|S|\varepsilon(\varphi)$. Averaging over $g$ and using~\eqref{eq:gammaCayley} proves the claim.
\end{proof}

\begin{remark}[Limit of the method]\label{rem:limit}
Let $|S|=d\ge2$. The involutions in one factor may be taken distinct, since equal commuting involutions cancel in pairs, which only lowers $\sum_j\sqrt{t_j}$. A ball of radius $\ell$ in $\Cay(\Gamma,S)$ has at most $2d^\ell$ elements, so $t_j\le2d^\ell$. Moreover $|g|\le\ell\sum_jt_j$, where $|g|$ denotes word length. Hence
\[
\Bigl(\sum_j\sqrt{t_j}\Bigr)^2\ell^2\;\ge\;\max\Bigl(|g|\,\ell,\ \frac{|g|^2}{2d^\ell}\Bigr)\;\gtrsim\;|g|\log_d|g| .
\]
In a bounded-degree graph on $N$ vertices most elements have $|g|\gtrsim\log N/\log d$, so the bound of Theorem~\ref{thm:criterion} is always $\gtrsim\log N\log\log N$. Allowing different word lengths $\ell_j\ge1$ in different factors does not help: with $m_j=t_j\ell_j$ one has $\sum_jm_j\ge|g|$ and, since $t_j\le2d^{\ell_j}$, $\ell_j\gtrsim1+\log_dm_j$; hence $\sum_j\sqrt{t_j}\,\ell_j=\sum_j\sqrt{m_j\ell_j}\gtrsim\sum_j\sqrt{m_j(1+\log_dm_j)}\ge\sqrt{|g|(1+\log_d|g|)}$, because $h(u)=\sqrt{u(1+\log_du)}$ is increasing and subadditive on the positive integers ($h(u)/u$ is nonincreasing there). Theorem~\ref{thm:A} attains this order.
\end{remark}

\begin{remark}[The snowflake barrier]\label{rem:snowflake}
For every connected graph $G=(V,E)$, the metric $d_G^{1/2}$ on $V$ satisfies~\eqref{eq:Q}: by the triangle inequality each diagonal of a quadrilateral is at most half of its perimeter in $d_G$, so $d_G(x_1,x_3)+d_G(x_2,x_4)$ is at most the perimeter. The identity map gives $\gamma(G,(V,d_G^{1/2}))\ge\E_{u,v}d_G(u,v)$, which is $\gtrsim\log|V|/\log d$ for $d$-regular graphs. So no bound that uses only~\eqref{eq:Q} can go below the average distance. Theorem~\ref{thm:WW} gives a lower bound of the same order for a genuine Hadamard space.
\end{remark}

\section{Symmetric groups}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Kassabov's theorem~\cite{Kas07sym} there are $L\in\N$ and $\epsilon>0$ such that for every $m$ the group $\Sym(m)$ has a generating set of size at most $L$ whose Cayley graph is an $\epsilon$-expander. Here an $\epsilon$-expander is a regular graph whose normalized Laplacian has spectral gap at least $\epsilon$; for degree at most $2L$ this is equivalent, after changing $\epsilon$ by a factor depending only on $L$, to the vertex-expansion definition used in~\cite{Kas07sym}, by Cheeger's inequality. Let $T_m$ be this set together with the inverses of its elements, so $|T_m|\le2L$, and let $S_m=T_m\cup\{(1\,2)\}$.

\emph{Expansion.} Adding a generator leaves the variance of a function unchanged, and the Dirichlet form, normalized by the degree, decreases at most by the factor $|T_m|/|S_m|\ge1/2$. Hence $\Cay(\Sym(m),S_m)$ is a $(\epsilon/2)$-expander. The upper bound below uses only $|S_m|\le2L+1$ and the expansion of $T_m$ through the next step.

\emph{Short transpositions.} Let $\mathcal P$ be the set of ordered pairs $(i,j)$ of distinct elements of $\{1,\dots,m\}$, and let $\mathcal S$ be the Schreier graph on $\mathcal P$ with edges $\{p,\tau p\}$ for $p\in\mathcal P$ and $\tau\in T_m$, where $\pi(i,j)=(\pi(i),\pi(j))$. Let $p_0=(1,2)\in\mathcal P$ denote the ordered pair. For a function $F$ on $\mathcal P$ put $f(\pi)=F(\pi^{-1}p_0)$. Since $\pi\mapsto\pi^{-1}p_0$ is a surjection with fibres of equal size, $f$ and $F$ have the same variance, and since $(\pi\tau)^{-1}p_0=\tau^{-1}\pi^{-1}p_0$ and $T_m=T_m^{-1}$, they have the same Dirichlet forms. Hence the spectral gap of $\mathcal S$ is at least $\epsilon$. Since $\Sym(m)$ acts transitively on $\mathcal P$, $\mathcal S$ is connected and $|T_m|$-regular, possibly with loops, on fewer than $m^2$ vertices. A connected $d$-regular graph on $M$ vertices with spectral gap at least $\epsilon$ has diameter at most $C(d,\epsilon)\log M$: by the easy direction of Cheeger's inequality every set $A$ with $|A|\le M/2$ has at least $\epsilon|A|/2$ neighbours outside $A$, so balls grow geometrically until they contain half of the vertices, and two such balls meet (see~\cite[\S2]{HLW06}). Hence there is $C_1=C_1(L,\epsilon)$ such that for every $(a,b)\in\mathcal P$ there is $\pi=\tau_r\cdots\tau_1$ with $\tau_i\in T_m$, $r\le C_1\log m$ and $\pi(1)=a$, $\pi(2)=b$. Then $(a\,b)=\pi(1\,2)\pi^{-1}$ is a word of length at most $\ell:=2C_1\log m+1$ in $S_m$.

\emph{Factorization.} Every permutation is a product $\iota_1\iota_2$ of two involutions: a cycle $x_i\mapsto x_{i+1}$ (indices modulo $k$) equals $\rho_2\rho_1$, where $\rho_1\colon x_i\mapsto x_{-i}$ and $\rho_2\colon x_i\mapsto x_{1-i}$ are reflections of its support and $\rho_1$ is applied first, and reflections of disjoint cycles commute. Each $\iota_j$ is a product of $t_j\le m/2$ disjoint, hence pairwise commuting, transpositions. Thus Theorem~\ref{thm:criterion} applies with $T=2\sqrt{m/2}=\sqrt{2m}$ and gives
\[
\gamma(\Cay(\Sym(m),S_m),X)\le(2L+1)(2C_1\log m+1)^2\cdot2m\le C\,m\log^2m .
\]
Finally, $\log N=\log m!\ge m\log m-m$, and $\log m\le2\log\log N$ for $m\ge3$ since $m!\ge e^{\sqrt m}$. Hence $m\log^2m\le C''\log N\log\log N$ for all $m\ge3$ with an absolute constant $C''$, and we may take $C'=CC''$.
\end{proof}

\begin{remark}
The graphs $\Cay(\Sym(m),S_m)$ have girth $O(\log m)=O(\log\log N)$. Indeed, if $W$ is a word of length $r\le C_1\log m$ in $T_m$ with $W(1\,2)W^{-1}=(3\,4)$, then $\bigl((1\,2)\,W(1\,2)W^{-1}\bigr)^2$ is a nontrivial relator. Here the relevant free product $F$ has a factor $\mathbb Z/2$ for each involution in $S_m$ and a factor $\mathbb Z$ for each pair $\{\sigma,\sigma^{-1}\}$ with $\sigma\ne\sigma^{-1}$. Since $W(1\,2)W^{-1}\ne(1\,2)$ in $F$, the two involutions $(1\,2)$ and $W(1\,2)W^{-1}$ generate an infinite dihedral group in $F$, while their product has order $2$ in $\Sym(m)$. A cyclically reduced representative of this nontrivial element of the kernel of $F\to\Sym(m)$ gives a closed non-backtracking walk of length at most $4r+4$, which contains a cycle. So the girth is at most $4r+4$. This is consistent with the cone constructions of~\cite{Gro03,Kon12}, which require girth of order $\log N$. Cubes of disjoint transpositions in Cayley graphs of symmetric groups also appear, in the embedding direction, in recent work of Kravaris on $L_1$ and $L_2$ embeddings of symmetric groups~\cite{Kra25}.
\end{remark}

\begin{remark}[Structure of the argument]
Let $\sigma$ be uniform in $\Sym(m)$ and choose the factorization $\sigma=\iota_1\iota_2$ at random: in each cycle of $\sigma$ pick a uniformly random base point $b$, let $\iota_1$ act on the cycle as the reflection fixing $b$ and $\iota_2$ as the reflection exchanging $b$ and $\sigma(b)$. The joint law of $(\sigma,\iota_1,\iota_2)$ is invariant under simultaneous conjugation, so each transposition occurs among the factors of $\iota_1$ and $\iota_2$ with the same expected multiplicity, and the expected number of these transpositions is at most $m$. Lemma~\ref{lem:cube} then gives $\E_\sigma\mathcal E(\sigma)\le2m\,\E_\tau\mathcal E(\tau)$, with $\tau$ a uniform transposition: the Cayley graph of $\Sym(m)$ with respect to all transpositions satisfies $\gamma(\cdot,X)\le2m$ for every space $X$ satisfying~\eqref{eq:Q}, within a constant factor of its value $(m-1)/2$ for $X=\mathbb R$. In this form, Theorem~\ref{thm:A} is a comparison argument in the sense of Diaconis and Saloff-Coste~\cite{DSC93}: every transposition is a word of length at most $\ell$ in $S_m$.
\end{remark}

\begin{remark}[Alternating groups]\label{rem:alt}
The proof of Theorem~\ref{thm:A} applies to $\Alt(m)$, $m\ge6$, with $S$ consisting of Kassabov's expanding generating set of $\Alt(m)$ \cite{Kas07sym}, symmetrized, together with $(1\,2)(3\,4)$. Since $\Alt(m)$ is $4$-transitive, the Schreier graph on ordered $4$-tuples shows, as in the proof of Theorem~\ref{thm:A}, that every double transposition has word length $O(\log m)$. Write $\sigma\in\Alt(m)$ as $\iota_1\iota_2$ with involutions $\iota_1,\iota_2$; they have the same parity. If both are even, each is a product of pairwise commuting double transpositions. If both are odd, write $\iota_1=At$ and $\iota_2=t'B$ with transpositions $t,t'$ and even involutions $A,B$. Then $\sigma=A\,(tt')\,B$, and $tt'$ is the identity, a double transposition, or a $3$-cycle $(a\,b)(b\,c)=(a\,b)(d\,e)\cdot(d\,e)(b\,c)$ with $d,e\notin\{a,b,c\}$, which is a product of two double transpositions. Theorem~\ref{thm:criterion} then gives $\gamma(\Cay(\Alt(m),S),X)\le C\,m\log^2m\le C'\log N\log\log N$.
\end{remark}

\begin{corollary}\label{cor:Qclass}
For the graphs $G_m=\Cay(\Sym(m),S_m)$ of Theorem~\ref{thm:A},
\[
c\log N\;\le\;\sup_X\gamma(G_m,X)\;\le\;C'\log N\,\log\log N ,
\]
where the supremum is over all metric spaces $X$ satisfying~\eqref{eq:Q} and $c>0$ depends only on $D=\max_m|S_m|$.
\end{corollary}

\begin{proof}
The upper bound follows from the proof of Theorem~\ref{thm:A}, since Theorem~\ref{thm:criterion} applies to every space satisfying~\eqref{eq:Q}. For the lower bound apply Remark~\ref{rem:snowflake}: in a connected graph with $N$ vertices and maximum degree at most $D$, at least half of the vertices lie at distance $\ge\log_D(N/2)-1$ from any given vertex, so the average distance is at least $c\log N$; for the finitely many $N$ with $\log_D(N/2)-1\le1$ use instead that the average distance is at least $1-1/N\ge1/2$, and shrink $c$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:compression}]
Let $N=m!$ and $D=\max_m|S_m|$. A ball of radius $r$ in $G_m$ has at most $D^{r+1}$ elements, so for $r_m:=\lfloor\log(N/2)/\log D\rfloor-1$ at least half of all ordered pairs of vertices are at distance at least $r_m$. Since every edge has image of length at most $\rho_+(1)$ and $\rho_-$ is nondecreasing, \eqref{eq:poincare} and Theorem~\ref{thm:A} give $\tfrac12\rho_-(r_m)^2\le\gamma(G_m,X)\rho_+(1)^2\le C\rho_+(1)^2\log N\log\log N$. As $r_m\asymp\log N$, this is $\rho_-(r_m)\le C'\rho_+(1)\sqrt{r_m\log r_m}$. Since $r_{m+1}/r_m\to1$, every large $t$ lies in some $[r_m,r_{m+1}]$, and monotonicity gives $\rho_-(t)\le\rho_-(r_{m+1})\le C''\rho_+(1)\sqrt{t\log t}$; for $2\le t\le r_{m_0}$ use $\rho_-(t)\le\rho_-(r_{m_0})$ and enlarge the constant. For a coarse embedding one may take $\rho_+(1)<\infty$, and the compression exponent is at most $1/2$.
\end{proof}

\begin{remark}[Average distortion]\label{rem:distortion}
For a $1$-Lipschitz map $F$ from a graph $G=(V,E)$ to a metric space, the $L^1$ and $L^2$ average distortions are
\[
\frac{\E_{x,y}d_G(x,y)}{\E_{x,y}d(F(x),F(y))}\qquad\text{and}\qquad\frac{(\E_{x,y}d_G(x,y)^2)^{1/2}}{(\E_{x,y}d(F(x),F(y))^2)^{1/2}},
\]
with $x,y$ uniform in $V$. If $F\colon G_m\to X$ is $1$-Lipschitz and $X$ is CAT(0), then
\[
\E_{x,y}d(F(x),F(y))\le\bigl(\E_{x,y}d(F(x),F(y))^2\bigr)^{1/2}\le\gamma(G_m,X)^{1/2},
\]
while $\E_{x,y}d(x,y)\asymp\log N$. So the $L^1$ and the $L^2$ average distortion of $F$ are $\gtrsim\sqrt{\log N/\log\log N}$. In the other direction, let $X_{\mathrm{WW}}$ be the space of Theorem~\ref{thm:WW} and $\varphi\colon G_m\to X_{\mathrm{WW}}$ a map with Poincar\'e ratio at least $\frac{c}{2\log(2D)}\log N$, where $D=\max_m|S_m|$. The symmetrization $y\mapsto(\varphi(hy))_{h\in\Sym(m)}$, with the normalized $\ell_2$ metric, moves each edge $\{y,y\sigma\}$ by $\mathcal E_\varphi(\sigma)^{1/2}\le(|S_m|\,\varepsilon(\varphi))^{1/2}$ and has the same mean squared distance as $\varphi$; after rescaling it is a $1$-Lipschitz map into the Hadamard space $\ell_2(\Sym(m);X_{\mathrm{WW}})$ with $L^2$ average distortion $O(\sqrt{\log N})$.
\end{remark}

\section{\texorpdfstring{Tori and the groups $\PSL_m(\F_p)$}{Tori and the groups PSL(m,Fp)}}\label{sec:SL}

For odd $p$, root elements of $\SL_m(\F_p)$ have order $p$, and commuting root elements generate tori $(\mathbb Z/p)^t$ rather than cubes. We first extend Lemma~\ref{lem:cube} to tori. The proof uses averaging and telescoping in the spirit of arguments of Mendel and Naor for scaled Enflo type and metric cotype \cite[Remark~2.3]{MN07}, \cite[Lemmas~2.4 and~2.6]{MN08}, which concern long shifts in $(\mathbb Z/m)^t$; here the shift $\mathbf 1$ is short.

\begin{lemma}[Torus version]\label{lem:torus}
Let $X$ satisfy~\eqref{eq:Q}, let $p$ be a prime, and put $K_p=2(p-1)^2/p$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $t\ge1$ and every $f\colon(\mathbb Z/p)^t\to X$, with $\mathbf 1=e_1+\dots+e_t$,
\[
\E_x d\bigl(f(x),f(x+\mathbf 1)\bigr)^2\le K_p\sum_{s=1}^t\E_x d\bigl(f(x),f(x+e_s)\bigr)^2 .
\]
\item If $c_1,\dots,c_t\in\Gamma$ pairwise commute and $c_s^p=1$ for all $s$, then for every $\varphi\colon\Gamma\to X$
\[
\mathcal E_\varphi(c_1\cdots c_t)\le K_p\sum_{s=1}^t\mathcal E_\varphi(c_s).
\]
\end{enumerate}
\end{lemma}

For $p=2$ we have $K_2=1$, and (ii) is Lemma~\ref{lem:cube}.

\begin{proof}
(i) Write $\mathcal D(f)$ for the sum on the right. Let $A\subseteq\{1,\dots,t\}$ and $y\in(\mathbb Z/p)^t$, and apply Lemma~\ref{lem:enflo} to $B\mapsto f(y+\mathbf 1_B)$ on the cube of subsets $B\subseteq A$. The antipodal vertices $B$ and $A\setminus B$ differ by $\mathbf 1_{A\setminus B}-\mathbf 1_B$, which runs over $\{\pm1\}^A$ (extended by $0$ outside $A$) as $B$ runs over the subsets of $A$, and adjacent vertices differ by $\pm e_s$ with $s\in A$. Average over uniform $y$; the points $y+\mathbf 1_B$ are uniform, and $\E_xd(f(x),f(x-e_s))^2=\E_xd(f(x),f(x+e_s))^2$. This gives $\E_\sigma\E_zd(f(z),f(z+\sigma))^2\le\sum_{s\in A}\E_zd(f(z),f(z+e_s))^2$ for $\sigma$ uniform in $\{\pm1\}^A$. Now let $A$ contain each $s$ independently with probability $\kappa$. Then $\sigma$ has independent coordinates, equal to $\pm1$ with probability $\kappa/2$ each and to $0$ with probability $1-\kappa$; call this law $\mu_\kappa$. Hence
\[
\E_{\sigma\sim\mu_\kappa}\E_zd\bigl(f(z),f(z+\sigma)\bigr)^2\le\kappa\,\mathcal D(f).
\]
Next choose random vectors $\sigma^{(1)},\dots,\sigma^{(p-1)}$ as follows, independently for each coordinate $s$: with probability $1/p$ put $\sigma^{(1)}_s=\dots=\sigma^{(p-1)}_s=-1$; otherwise choose $i$ uniformly in $\{1,\dots,p-1\}$ and put $\sigma^{(i)}_s=1$ and $\sigma^{(i')}_s=0$ for $i'\ne i$. Then $\sum_i\sigma^{(i)}\equiv\mathbf 1\pmod p$, and each $\sigma^{(i)}$ has law $\mu_{2/p}$. Let $x$ be uniform and independent of the $\sigma^{(i)}$, and put $z_i=x+\sigma^{(1)}+\dots+\sigma^{(i-1)}$. Each $z_i$ is uniform and independent of $\sigma^{(i)}$, $z_1=x$ and $z_p=x+\mathbf 1$. By the triangle inequality and the Cauchy--Schwarz inequality,
\[
\E\,d\bigl(f(x),f(x+\mathbf 1)\bigr)^2\le(p-1)\sum_{i=1}^{p-1}\E\,d\bigl(f(z_i),f(z_i+\sigma^{(i)})\bigr)^2\le(p-1)^2\cdot\frac2p\,\mathcal D(f).
\]
(ii) For $x\in\Gamma$ apply (i) to $f_x(v)=\varphi(xc_1^{v_1}\cdots c_t^{v_t})$, $v\in(\mathbb Z/p)^t$, which is well defined because the $c_s$ commute and $c_s^p=1$, and average over $x$ as in the proof of Lemma~\ref{lem:cube}.
\end{proof}

\begin{remark}
The order of $K_p$ in $p$ cannot be improved, even for Hilbert spaces. For $f(x)=\omega^{x_1+\dots+x_j}\in\mathbb C$ with $\omega=e^{2\pi i/p}$, the left side of (i) is $|\omega^j-1|^2$ and the sum on the right is $j|\omega-1|^2$ (for $t\ge j$), and $\max_j\sin^2(\pi j/p)/(j\sin^2(\pi/p))=(c_0+o(1))p$ with $c_0=\max_{\theta>0}\pi^{-1}\theta^{-1}\sin^2\theta\approx0.23$, while $K_p<2p$.
\end{remark}

\begin{thm}\label{thm:criterion-p}
Let $p$ be a prime. Theorem~\ref{thm:criterion} remains true if ``pairwise commuting involutions'' is replaced by ``pairwise commuting elements $c$ with $c^p=1$'' and the bound by $K_p|S|\ell^2T^2$.
\end{thm}

\begin{proof}
The proof of Theorem~\ref{thm:criterion} applies verbatim, with Lemma~\ref{lem:torus}(ii) in place of Lemma~\ref{lem:cube}.
\end{proof}

\begin{lemma}\label{lem:singles}
In Theorems~\ref{thm:criterion} and~\ref{thm:criterion-p}, some of the factors $a_j$ may be single elements, of arbitrary order, of $S$-word length at most $\ell$, counted with $t_j=1$. Moreover, the prime may depend on the factor, with $K_p$ replaced by the largest of the constants used.
\end{lemma}

\begin{proof}
For a single factor, Lemma~\ref{lem:words} gives $\mathcal E(a_j)\le\ell^2\mathcal E_S\le K_p\ell^2\mathcal E_S$, since $K_p\ge1$. For a factor of pairwise commuting elements $c$ with $c^{p_j}=1$, Lemmas~\ref{lem:torus}(ii) and~\ref{lem:words} give $\mathcal E(a_j)\le K_{p_j}t_j\ell^2\mathcal E_S$. The rest of the proof of Theorem~\ref{thm:criterion} is unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
For $m\ge3$ the group $\PSL_m(\F_p)$ is simple. By Kassabov, Lubotzky and Nikolov~\cite{KLN06} there are $L'$ and $\epsilon'>0$ such that every such group has a generating set of size at most $L'$ whose Cayley graph is an $\epsilon'$-expander; let $R_m$ be this set together with inverses. For $m$ divisible by $3$, such generating sets for $\SL_m(\F_p)$ are constructed in~\cite{Kas07lat}, and the argument below applies with $R_m$ replaced by such a set. We write elements of $\PSL_m(\F_p)$ as matrices modulo scalars. Let $T_m$ be as in the proof of Theorem~\ref{thm:A}. For $\pi\in\Sym(m)$ let $P_\pi$ be the permutation matrix with $P_\pi e_i=e_{\pi(i)}$, and let $\tilde P_\pi=P_\pi\operatorname{diag}(\operatorname{sgn}\pi,1,\dots,1)\in\SL_m(\F_p)$. Put $e_{ij}(\lambda)=I+\lambda E_{ij}$ for $i\ne j$ and $\lambda\in\F_p$, and
\[
S'_m=R_m\cup\{e_{12}(1)^{\pm1}\}\cup\{\tilde P_\tau^{\pm1}:\tau\in T_m\}.
\]
Then $|S'_m|\le2L'+2+4L$, and, as in the proof of Theorem~\ref{thm:A}, with the factor $|R_m|/|S'_m|$ in place of $1/2$, the Cayley graphs form an expander family (expanders in the spectral sense).

If $\pi=\tau_r\cdots\tau_1$ with $\tau_i\in T_m$, then $\tilde P_{\tau_r}\cdots\tilde P_{\tau_1}=P_\pi D$ with $D$ diagonal with entries $\pm1$, so it conjugates $e_{12}(1)$ to $e_{\pi(1)\pi(2)}(\pm1)$. As in the proof of Theorem~\ref{thm:A}, for all $i\ne j$ one of $e_{ij}(1)$ and $e_{ij}(-1)=e_{ij}(1)^{-1}$ is a word of length at most $\ell=2C_1\log m+1$ in $S'_m$. Hence $e_{ij}(\lambda)$ has length at most $\lfloor p/2\rfloor\ell$ for every $\lambda\in\F_p$, representing $\lambda$ by an integer in $[-\lfloor p/2\rfloor,\lfloor p/2\rfloor]$.

Over a field, every element of $\SL_m$ is a product of four unitriangular matrices, alternately upper and lower~\cite{VSS11}; the same then holds in $\PSL_m(\F_p)$. Let $u$ be upper unitriangular and split $\{1,\dots,m\}$ into an initial block of size $\lceil m/2\rceil$ and a final block of size $\lfloor m/2\rfloor$. Then
\[
u=\begin{pmatrix}U_1&Y\\0&U_2\end{pmatrix}=\begin{pmatrix}I&YU_2^{-1}\\0&I\end{pmatrix}\begin{pmatrix}U_1&0\\0&U_2\end{pmatrix}.
\]
The first factor equals $I+\sum\lambda_{il}E_{il}=\prod e_{il}(\lambda_{il})$, with $i$ in the first block, $l$ in the second and $\lambda_{il}$ the entries of $YU_2^{-1}$; since $E_{il}E_{i'l'}=0$ for such pairs, the factors $e_{il}(\lambda_{il})$ commute, and each has order $p$ or is trivial. Recursing in the two diagonal blocks, which have disjoint index sets, writes $u$ as a product of $\lceil\log_2m\rceil$ factors. The factor of level $j\ge0$ is a product of pairwise commuting elements $e_{il}(\lambda_{il})$, at most one for each pair $(i,l)$ with $i<l$ in the same block of level $j$ but in different blocks of level $j+1$. The blocks of level $j$ have sizes $q$ or $q+1$, where $m=2^jq+r$ with $0\le r<2^j$, and a block of size $b$ contributes $\lfloor b^2/4\rfloor$ pairs. A direct count gives $t_j\le(m^2-s^2)/2^{j+2}\le m^2/2^{j+2}$, with $s=r$ if $q$ is even and $s=2^j-r$ if $q$ is odd. Hence $\sum_j\sqrt{t_j}\le(m/2)\sum_{j\ge0}2^{-j/2}<1.71\,m$. The same holds for lower unitriangular matrices, by transposition. Thus Theorem~\ref{thm:criterion-p} applies with $\lfloor p/2\rfloor\ell$ in place of $\ell$ and with $T<4\cdot1.71\,m<7m$, and gives
\[
\gamma(\Cay(\PSL_m(\F_p),S'_m),X)\le K_p\,|S'_m|\,\lfloor p/2\rfloor^2\ell^2\cdot49m^2\le C\,\frac{(p-1)^4}{p}\,m^2\log^2m ,
\]
Finally $\log N\asymp m^2\log p$ and $\log m\lesssim\log\log N$, with absolute implied constants, which gives the second inequality.
\end{proof}

\begin{remark}\label{rem:primepower}
The same argument applies to $\PSL_m(\F_q)$ for a fixed prime power $q=p^a$: add to $S'_m$ the elements $e_{12}(\beta)^{\pm1}$ for $\beta$ in an $\F_p$-basis of $\F_q$, so that every $e_{ij}(\lambda)$, $\lambda\in\F_q$, is a product of at most $a\lfloor p/2\rfloor$ elements of length at most $\ell$; the constant then depends on $q$.
\end{remark}

\begin{remark}\label{rem:optimal}
For fixed $p$, Theorem~\ref{thm:B} is optimal for the version of the method that uses elementary transvections. A set of pairwise commuting elementary transvections involves at most $m^2/4$ positions, so a factor with $t_j$ of them takes at most $\binom{m^2}{t_j}(p-1)^{t_j}$ values; covering $N\ge p^{m^2-O(\log m)}$ elements then forces $T\gtrsim m$. If the transvections used have word length at most $\ell$, at most $2d^\ell$ of them are available (Remark~\ref{rem:limit}), and the same count forces $T\gtrsim m^2/d^{\ell/2}$ when $2d^\ell<m^2$; in all cases $T^2\ell^2\gtrsim m^2\log^2m$. Improving the second factor $\log\log N$ would need other commuting elements of order $p$ with short words (for $p=2$, cubes of other involutions).
\end{remark}

\begin{remark}\label{rem:congruence}
For the congruence families $\SL_k(\F_p[t]/(f))$ of fixed rank, with generators reduced from a fixed finite subset of $\SL_k(\F_p[t])$, the method gives nothing beyond the trivial bound, in accordance with~\cite[Theorem~G]{Tom26}. Indeed, let the entries of the lifted generators have degree at most $D_0$, and let $M=\deg f$. If $\ell\ge M/(4pD_0)$ then already $\ell^2\gtrsim M^2$ for fixed $p$. Otherwise every involution of length at most $\ell$ lifts, along its word, to a matrix over $\F_p[t]$ of degree at most $\ell D_0$, and lifts of commuting involutions commute and are involutions, because all degrees stay below $M$. A product of commuting lifts $\tilde c_s$ has degree at most $(k-1)\ell D_0$. For $p=2$, the $\tilde c_s-I$ are commuting matrices of square zero, so any product of $k$ of them vanishes, and $\prod_s\tilde c_s=\prod_s(I+(\tilde c_s-I))$ is a sum of products of at most $k-1$ of them. For $p$ odd, the $P_s=(I-\tilde c_s)/2$ are commuting idempotents; the algebra they generate over $\F_p(t)$ has at most $k$ minimal idempotents, so it is generated by at most $k-1$ of the $P_s$, each minimal idempotent is a product of at most $k-1$ factors $P_{s_i}$ or $I-P_{s_i}$, and $\prod_s\tilde c_s=\prod_s(I-2P_s)$ is a signed sum of minimal idempotents. For elements of order $p$, as in Theorem~\ref{thm:criterion-p}, the same holds when $p\ell D_0<M$: then $\tilde c_s^p=I$, so the $\tilde c_s-I$ are commuting nilpotent matrices, and again $\prod_s\tilde c_s$ is a sum of products of at most $k-1$ of them. So each factor $a_j$ lifts to degree $\le(k-1)\ell D_0$, and $g$ to degree $\le k_g(k-1)\ell D_0$, where $k_g$ is the number of factors. There are at most $p^{k^2cM}$ matrices over $\F_p[t]$ with entries of degree $<cM$, while $|\SL_k(\F_p[t]/(f))|\asymp p^{(k^2-1)M}$; so for $c<(k^2-1)/k^2$ most $g$ have no lift of degree below $cM$, hence $k_g\gtrsim M/(k\ell D_0)$, and $(\sum_j\sqrt{t_j})^2\ell^2\ge k_g^2\ell^2\gtrsim M^2$, which is of the order of the squared diameter. For these generating sets, unbounded rank is therefore essential for the method. Boundedly many additional generators already change this (Theorem~\ref{thm:D}), and Proposition~\ref{prop:E} gives the limit of the method at bounded rank.
\end{remark}

\section{Classical groups of unbounded rank}\label{sec:classical}

We use the following standard facts on finite groups of Lie type. Let $G$ be one of the groups of Theorem~\ref{thm:C} other than $\PSL_{r+1}(q)$, where $r\ge4$ is the rank of the $BN$-pair, that is, the relative rank. Let $\tilde G$ be the corresponding simply connected group, so that $G=\tilde G/Z(\tilde G)$. For the untwisted types $\tilde G$ is the simply connected Chevalley group over $\F_q$; for the twisted types it is Steinberg's twisted group, generated by its root subgroups. The relative root system $\Phi$ is of type $B_r$, $C_r$ or $D_r$ for $\Omega_{2r+1}$, $\mathrm{Sp}_{2r}$ and $\Omega^+_{2r}$, and of type $C_r$, $BC_r$ and $B_r$ for $\mathrm{SU}_{2r}$, $\mathrm{SU}_{2r+1}$ and $\Omega^-_{2r+2}$. We realize it in $\mathbb R^r$, with roots among $\pm e_i\pm e_j$, $\pm e_i$ and $\pm2e_i$, and take as positive roots $e_i-e_j$ ($i<j$), $e_i+e_j$, $2e_i$ and $e_i$. For each $\alpha\in\Phi$ with $\alpha/2\notin\Phi$ there is a root subgroup $U_\alpha\le\tilde G$; in type $BC_r$ we write $U_{\pm2e_i}$ for the centre of $U_{\pm e_i}$. The following hold; see \cite[Lemmas~15, 17, 19 and 20, and \S11]{Ste68} and \cite[5.2.2, 5.3.3, 7.2 and Chapter~13]{Car72}.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item $U_\alpha\cong(\F_q,+)$ or $(\F_{q^2},+)$, except for $\alpha=\pm e_i$ in type $BC_r$, where $|U_\alpha|=q^3$.
\item If $\alpha,\beta$ are not proportional, then $[U_\alpha,U_\beta]\subseteq\prod U_{i\alpha+j\beta}$ over the roots $i\alpha+j\beta$ with $i,j\ge1$; in particular $U_\alpha$ and $U_\beta$ commute if there is no such root.
\item For every closed set $\Psi$ of positive roots, the subgroup generated by the $U_\alpha$, $\alpha\in\Psi$, is the product of the $U_\alpha$ with $\alpha\in\Psi$ and $\alpha/2\notin\Phi$, taken in any fixed order, with uniqueness of expression.
\item For $\alpha=e_i-e_j$ the element $n_\alpha=x_\alpha(1)x_{-\alpha}(-1)x_\alpha(1)$ of $\langle U_\alpha,U_{-\alpha}\rangle$ satisfies $n_\alpha U_\beta n_\alpha^{-1}=U_{s_\alpha\beta}$ for all $\beta$, where $s_\alpha$ is the reflection; the $s_{e_i-e_j}$ generate the group $\Sym(r)$ of permutations of the coordinates.
\item Every element of $\tilde G$ is a product of at most five elements, alternately of $U^+=\prod_{\alpha>0}U_\alpha$ and $U^-=\prod_{\alpha<0}U_\alpha$. For the untwisted types it is a product $u_1v_1u_2v_2$ of four \cite{VSS11}. For the twisted types over finite fields see \cite{Smo13}; by \cite[Theorem~1.4 and Proposition~5.1]{GM25}, four factors suffice for $\mathrm{SU}_{2r}$ and $\Omega^-_{2r+2}$ and five for $\mathrm{SU}_{2r+1}$, over every field. (Over finite fields the elementary twisted groups considered there are the groups $\tilde G$.)
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
For $\PSL_{r+1}(q)$ this is Theorem~\ref{thm:B} and Remark~\ref{rem:primepower}. Let $G$ be one of the other groups.

\emph{Generators.} By \cite{Kas07lat} and \cite{Nik07} (announced in \cite{KLN06}) there are $L'$ and $\epsilon'>0$, independent of $q$ and $r$, and a symmetric generating set $R$ of $G$ with $|R|\le2L'$ whose Cayley graph is an $\epsilon'$-expander. Let $T_r$ be as in the proof of Theorem~\ref{thm:A}. For $\tau\in T_r$ fix a decomposition of $\tau$ into transpositions $(i\,j)$, and let $\tilde n_\tau\in\tilde G$ be the corresponding product of the elements $n_{e_i-e_j}$ of (R4); then $\tilde n_\tau U_\beta\tilde n_\tau^{-1}=U_{\tau\beta}$. Let $\mathcal B$ consist of those of $e_1-e_2$, $\pm(e_1+e_2)$, $\pm2e_1$, $\pm e_1$ that are roots $\alpha$ with $\alpha/2\notin\Phi$; they represent the orbits of $\Sym(r)$ on such roots. Let $S$ consist of $R$ together with the images in $G$ of the elements $\tilde n_\tau^{\pm1}$, $\tau\in T_r$, and of the elements of $U_\beta\setminus\{1\}$, $\beta\in\mathcal B$. Then $|S|\le2L'+4L+5q^3$, and, as in the proof of Theorem~\ref{thm:A}, the Cayley graphs $\Cay(G,S)$ are expanders.

\emph{Short root elements.} Let $\alpha$ be a root with $\alpha/2\notin\Phi$ and let $u\in U_\alpha$. Write $\alpha=\pi\beta$ with $\beta\in\mathcal B$; it suffices that $\pi(1)=a$ and $\pi(2)=b$ if $\alpha=\pm e_a\pm e_b$, and that $\pi(1)=a$ if $\alpha\in\{\pm e_a,\pm2e_a\}$. By the Schreier graph argument in the proof of Theorem~\ref{thm:A} we may take $\pi=\tau_h\cdots\tau_1$ with $\tau_i\in T_r$ and $h\le C_1\log r$. Then $\tilde n=\tilde n_{\tau_h}\cdots\tilde n_{\tau_1}$ satisfies $\tilde nU_\beta\tilde n^{-1}=U_\alpha$, so $u=\tilde nu_0\tilde n^{-1}$ with $u_0\in U_\beta$, and $u$ has $S$-word length at most $\ell:=2C_1\log r+1$.

\emph{Factorization.} By (R5) it suffices to factor elements $u\in U^+$; the case of $U^-$ is symmetric. The sets $\Phi_A^+=\{e_i-e_j:i<j\}$ and $\Psi=\Phi^+\setminus\Phi_A^+$ are closed, so by (R3) $u=u_Lu_P$, where $u_L$ lies in the product of the $U_{e_i-e_j}$ with $i<j$, and $u_P$ in the product of the $U_\alpha$ with $\alpha\in\Psi$.

For $u_L$ we use the recursive splitting of the proof of Theorem~\ref{thm:B}. If $\{1,\dots,r\}=I_1\sqcup I_2$ is split into an initial and a final block, then by (R3) $u_L=u_{12}u_1u_2$, where $u_{12}$ is a product of elements $x_{e_i-e_l}(\lambda_{il})\in U_{e_i-e_l}$ with $i\in I_1$ and $l\in I_2$, and $u_1$, $u_2$ lie in the products of the root subgroups $U_{e_i-e_j}$ with $i<j$ in $I_1$, respectively in $I_2$. By (R2) the factors of $u_{12}$ pairwise commute, and so do the root subgroups of $I_1$ with those of $I_2$, since no combination $i\alpha+j\beta$ with $i,j\ge1$ of two such roots is a root. Recursing as in the proof of Theorem~\ref{thm:B}, $u_L$ becomes a product of $\lceil\log_2r\rceil$ factors. Each factor is a product of $t_j$ pairwise commuting elements of root subgroups $U_{e_i-e_l}$, which are isomorphic to $(\F_q,+)$ or $(\F_{q^2},+)$, so their elements have order $p$, and $\sum_j\sqrt{t_j}<1.71\,r$.

For $u_P$ let $Z_P$ be the product of the $U_{e_i+e_j}$, $i<j$, together with the $U_{2e_i}$ if $\Phi$ is of type $C_r$, that is, for $\mathrm{Sp}_{2r}$ and $\mathrm{SU}_{2r}$. Any two of these roots have coordinate sum $2$, so every combination $i\alpha+j\beta$ with $i,j\ge1$ has coordinate sum at least $4$ and is not a root. By (R2), $Z_P$ is abelian, and its root elements have order $p$. In types $C_r$ and $D_r$, $u_P\in Z_P$ is a product of at most $r(r+1)/2$ pairwise commuting elements of order $p$. In types $B_r$ and $BC_r$, by (R3) with the roots $e_1,\dots,e_r$ placed first, $u_P=y_1\cdots y_r\,z$ with $y_i\in U_{e_i}$ and $z\in Z_P$. We take the $y_i$ as single factors (Lemma~\ref{lem:singles}; in type $BC_r$ with $p=2$ they may have order $4$), and $z$ as one factor of at most $r(r-1)/2$ pairwise commuting elements of order $p$.

Hence every element of $U^+$, and similarly every element of $U^-$, is a product of factors as in Theorem~\ref{thm:criterion-p} and Lemma~\ref{lem:singles}, all of whose elements lie in root subgroups and have $S$-length at most $\ell$, with $\sum_j\sqrt{t_j}<1.71\,r+r+r$. By (R5), every element of $\tilde G$, and hence of $G$, has such a factorization with $T<5\cdot3.71\,r<19\,r$, and Theorem~\ref{thm:criterion-p} with Lemma~\ref{lem:singles} gives
\[
\gamma(\Cay(G,S),X)\le K_p\,(2L'+4L+5q^3)\,(2C_1\log r+1)^2\cdot361\,r^2\le C_q\,r^2\log^2r .
\]
Finally $\log N\asymp_q r^2$ and $\log r\lesssim\log\log N$.
\end{proof}

\begin{remark}
For fixed $q$ the bound is optimal for factorizations into elements of root subgroups, by the count in Remark~\ref{rem:optimal}: there are $O(r^2)$ root subgroups, of order at most $q^3$.
\end{remark}

\section{Bounded rank}\label{sec:bounded}

For $\SL_k(\F_p[t]/(f))$ and the reductions of a fixed finite generating set of $\SL_k(\F_p[t])$, the method gives only the trivial bound (Remark~\ref{rem:congruence}), while $\gamma_\Had$ is of order $\log^2N$ for these generating sets, with constants depending on the fixed set \cite[Theorem~6.5]{Tom26}; for the generating set $\{e_{ij}(\pm1),e_{ij}(\pm t)\}$ see also \cite[Theorem~G(i)]{Tom26}.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Let $\bar t$ be the class of $t$; since $f$ is irreducible of degree $M\ge2$, $\bar t\ne0$. The group $\SL_k(\F_p[t])$ is a lattice in $\SL_k(\F_p((t^{-1})))$, which has property (T) for $k\ge3$, so it has property (T) \cite[Chapter~1]{BHV08}, and its finite quotients with the images of $R$ form an expander family \cite[Chapter~3]{Lub94}. Adding the $h_l^{\pm1}$ keeps this, as in the proof of Theorem~\ref{thm:A}. Fixed elements of $\SL_k(\F_p[t])$, such as the monomial matrices of $\SL_k(\F_p)$, the elements $e_{ij}(\pm1)$, and
\[
\Theta=\begin{pmatrix}t&-1\\1&0\end{pmatrix}\oplus I_{k-2},
\]
have $R_f$-length bounded independently of $f$.

\emph{Polynomials of low degree.} On $\mathrm{span}(e_1,e_2)$ we have $\Theta+\Theta^{-1}=t$; hence, for $g\in\F_p[t]$ of degree less than $b$, the identity $g(t)e_1=g(\Theta+\Theta^{-1})e_1$ gives $g(t)e_1=\sum_{|j|<b}c_j\Theta^je_1$ with $c_j\in\F_p$. Since $\Theta$ fixes $e_3$, we have $\Theta^je_{13}(c)\Theta^{-j}=I+c\,(\Theta^je_1)e_3^{\mathsf T}$, and these matrices commute. Hence $e_{13}(g)=W_+W_-$, where
\[
W_+=e_{13}(c_0)\,\Theta\,e_{13}(c_1)\,\Theta\cdots\Theta\,e_{13}(c_{b-1})\,\Theta^{-(b-1)},
\]
\[
W_-=\Theta^{-1}e_{13}(c_{-1})\,\Theta^{-1}\cdots\Theta^{-1}e_{13}(c_{-b+1})\,\Theta^{b-1}.
\]
Representing the $c_j$ in $[-\lfloor p/2\rfloor,\lfloor p/2\rfloor]$, the image of $e_{13}(g)$ in $\SL_k(\F_q)$ has $S_f$-length $O_{k,p,R}(b)$.

\emph{Offsets.} Since $h_le_{13}(\lambda)h_l^{-1}=e_{13}(\bar t^{\,b^l}\lambda)$, for $o=\sum_{l=1}^d\delta_lb^l$ with $0\le\delta_l<b$ we get $e_{13}(\bar t^{\,o}g(\bar t))=H_oe_{13}(g(\bar t))H_o^{-1}$, where $H_o=h_1^{\delta_1}\cdots h_d^{\delta_d}$ has length at most $d(b-1)$. Every $\lambda\in\F_q$ is a sum $\sum_o\bar t^{\,o}g_o(\bar t)$ over the multiples $o$ of $b$ below $M\le b^{d+1}$, with $\deg g_o<b$. Hence $e_{13}(\lambda)$ is a product of at most $\lceil M/b\rceil$ pairwise commuting elements of order $p$, each of length $\ell=O_{k,p,R}(db)$. Conjugating by monomial matrices gives the same for every $e_{ij}(\lambda)$.

\emph{Conclusion.} By \cite{VSS11} every element of $\SL_k(\F_q)$ is a product of four unitriangular matrices, each of which is $\prod_{i<j}e_{ij}(\lambda_{ij})$ in a fixed order. Consequently Theorem~\ref{thm:criterion-p} applies with $T=2k(k-1)\lceil M/b\rceil^{1/2}$, and
\[
\gamma(\Cay(\SL_k(\F_q),S_f),X)\le K_p|S_f|\,\ell^2T^2\le C(k,p,R)\,d^3Mb\le C(k,p,R)\,d^3M^{1+1/(d+1)} .
\]
Moreover $\log N\asymp_{k,p}M$. The lower bound for $R_f$ is \cite[Theorem~6.5]{Tom26}, applied to the generating set $R$ of $\SL_k(\F_p[t])$.
\end{proof}

\begin{remark}
The exponents of the $h_l$ must grow with $M$. Let $R'$ be a fixed finite set of diagonal matrices with entries $\pm t^a$, at least one of them with a nonzero exponent. Then $R\cup R'$ generates $\SL_k(\F_p[t,t^{-1}])$: conjugation gives all $e_{13}(t^{-na}\F_p[t])$, and $\SL_k$ is generated by elementary matrices over the Euclidean ring $\F_p[t,t^{-1}]$. So \cite[Theorem~6.5]{Tom26}, with the set of places $\{0,\infty\}$, gives order $\log^2N$ again for the reductions of $R\cup R'$. With $d\asymp\log M$ pairs, the proof above gives $O(\log N(\log\log N)^3)$; but then the degree grows like $\log\log N$, and the guaranteed spectral gap degrades to $\gtrsim1/\log\log N$. (See Question~\ref{q:bounded}.)
\end{remark}

\begin{proposition}\label{prop:E}
Let $G=\SL_k(\F_q)$ with $q=p^M$, and let $S$ be a symmetric generating set. Let $V_0\subseteq V_1\subseteq\cdots$ be $\F_p$-subspaces of $\F_q$ with $\F_p\subseteq V_0$ and $V_DV_{D'}\subseteq V_{D+D'}$. Suppose all entries of the elements of $S$ lie in $V_1$, and $\dim V_D\le C_VD^\kappa$ for all $D\ge1$, where $\kappa\ge1$. Suppose every $g\in G$ has a factorization as in Theorem~\ref{thm:criterion-p}, with the characteristic $p$ as the prime, together with single factors as in Lemma~\ref{lem:singles}, all elements having $S$-length at most $\ell$. Then $T^2\ell^2\ge c\,M^{1+1/\kappa}$, where $c>0$ depends only on $k$, $p$, $|S|$, $\kappa$ and $C_V$.
\end{proposition}

\begin{proof}
The entries of a word of length at most $\ell$ lie in $V_\ell$. If $c^p=1$, then $Y=c-I$ satisfies $Y^p=c^p-I=0$. Commuting nilpotent matrices are simultaneously strictly upper triangular, so any product of $k$ of them vanishes. Hence a factor $a_j=\prod_s(I+Y_s)$ of pairwise commuting elements of order $p$ equals $\sum_{|J|\le k-1}\prod_{s\in J}Y_s$, and its entries lie in $V_{(k-1)\ell}$; single factors have their entries in $V_\ell$. Hence every factor lies in the set $\mathcal A$ of matrices with entries in $V_{k\ell}$, and $|\mathcal A|\le p^{k^2C_V(k\ell)^\kappa}$.

Put $\Lambda=\ell^{\kappa-1}$, and call a factor big if $t_j\ge\Lambda$. There are at most $T/\sqrt\Lambda$ big factors. The small factors satisfy $\sum t_j\le\sqrt\Lambda\,T$, since $t_j<\Lambda$ implies $t_j\le\sqrt\Lambda\sqrt{t_j}$. Write each small factor as a word of length at most $\ell t_j$, separate consecutive factors by a symbol, and record the big factors as elements of $\mathcal A$; this determines $g$. Since there are at most $T$ factors,
\[
(k^2-1)M-1\le\log_p|G|\le(\ell\sqrt\Lambda\,T+2T+1)\log_p(|S|+2)+\frac T{\sqrt\Lambda}\,k^2C_V(k\ell)^\kappa\le C\,T\,\ell^{(\kappa+1)/2},
\]
because $\ell\sqrt\Lambda=\ell^\kappa/\sqrt\Lambda=\ell^{(\kappa+1)/2}$. Hence $T^2\ell^2\ge c\,M^2\ell^{1-\kappa}$.

On the other hand, every $g$ satisfies $|g|\le\ell\sum_jt_j\le\ell T^2$, and most $g$ satisfy $|g|\ge cM$ (Remark~\ref{rem:limit}). So $T^2\ell^2\ge c\,M\ell$. The first bound gives the claim if $\ell\le M^{1/\kappa}$, and the second otherwise.
\end{proof}

\begin{remark}
(i) For $R_f$ one may take $V_D$ spanned by the $\bar t^{\,j}$ with $j\le D_0D$, where $D_0$ bounds the degrees of the entries of $R$. Then $\kappa=1$, and Proposition~\ref{prop:E} recovers Remark~\ref{rem:congruence}. For $S_f$ as in Theorem~\ref{thm:D}, take $V_D$ spanned by the $\bar t^{\,e}$ with $e\in[0,D_0D]+\{\sum_ln_lb^l:n_l\in\mathbb Z,\ \sum_l|n_l|\le D\}$. Then $\dim V_D\le(D_0D+1)(2D+1)^d$, so $\kappa=d+1$, and the exponent $1+1/(d+1)$ of Theorem~\ref{thm:D} is exactly the exponent of the method for $S_f$, with a uniform word length $\ell$ as in Theorem~\ref{thm:criterion-p}. For an arbitrary $S$ whose elements have $s$ distinct entries outside $\F_p$, the span of the monomials of degree at most $D$ in these entries gives $\kappa\le s$.

(ii) The same bound holds, with $c$ depending also on the primes involved, if some factors consist of pairwise commuting elements of a prime order $p'\ne p$, as Lemma~\ref{lem:singles} allows (for instance commuting involutions when $p$ is odd). Such elements are semisimple and generate an elementary abelian $p'$-group of rank at most $k-1$, which is generated by $k-1$ of them. Consequently such a factor takes at most $(2|S|)^{(k-1)\ell}(p')^{k-1}$ values. There are at most $T$ such factors, and each contributes $O_{p'}(\ell)\le O(\ell^{(\kappa+1)/2})$ to $\log_p|G|$ in the count above.

(iii) The proof applies verbatim to families of subgroups $G_M\le\mathrm{GL}_K(\F_{p^M})$ with $K$ and $p$ fixed and $\log|G_M|\gtrsim M$, for instance to the other groups of Lie type of bounded rank over $\F_{p^M}$. This extends the limitation stated after Theorem~\ref{thm:D} to these families. Note that Proposition~\ref{prop:E} limits the method, not $\gamma_\Had$.
\end{remark}

\section{Open questions}\label{sec:questions}

\begin{question}
Is $\gamma_\Had(\Cay(\Sym(m),S_m))$ of order $\log N$ or of order $\log N\log\log N$? More generally, is there a bounded-degree expander family with $\gamma_\Had=O(\log N)$, so that Theorem~\ref{thm:WW} is sharp?
\end{question}

Within the method of Theorem~\ref{thm:criterion}, removing the factor $\log\log N$ requires bounding the displacement under transpositions of length $\ell\asymp\log m$ by $o(\ell^2)\,\mathcal E_S$ on average (Remark~\ref{rem:limit}). Markov type~$2$ would give a bound of this kind for random words of length $\ell$, but CAT(0) spaces need not have Markov type~$2$ \cite{Kon12}, \cite[Table~1]{EMN19}.

\begin{question}
What is the order of $\gamma_\Had$ for Kassabov's expanders on $\SL_{3k}(\F_p)$ with respect to his block-elementary generators~\cite{Kas07lat}, for which $\gamma_\Had\gtrsim\log N$ by Theorem~\ref{thm:WW}? The same question is open for the related generating set of \cite[Corollary~6.3]{Tom26}.
\end{question}

Theorems~\ref{thm:criterion} and~\ref{thm:criterion-p} would give $O_p(\log N(\log\log N)^2)$ if single-entry transvections had word length $O(\log k)$ in these generators. This is not the case. In \cite[\S4.1]{Kas07lat} the ring $\mathrm M_k(\F_p)$ is generated by the signed cyclic shift $A=\sum_{i<k}e_{i,i+1}+(-1)^{k-1}e_{k,1}$ and by $B=e_{1,2}$, and the generating set of $\SL_{3k}(\F_p)=\SL_3(\mathrm M_k(\F_p))$ consists of the $28$ block elementary matrices $e_{ij}(\pm1)$, $i\ne j$, and $e_{ij}(\pm A)$, $e_{ij}(\pm B)$, $|i-j|=1$. The block entries of a word of length $\ell$ are noncommutative polynomials of degree at most $\ell$ in $A$ and $B$. For $\ell<k$ they are spanned by the $A^j$, which have zero diagonal for $1\le j<k$, and by the off-diagonal matrices $A^aBA^b=\pm e_{1-a,2+b}$ (indices modulo $k$) with $a+b<\ell$, since $BA^jB=0$ for $j<k-1$. Hence every block entry has constant diagonal, and the transvections $I+\lambda e_{(i,s),(j,s)}$ with $i\ne j$ and $\lambda\ne0$ have word length at least $k$. The generating set of \cite[Corollary~6.3]{Tom26} is $\{e_{ij}(\pm I),e_{ij}(\pm\sigma),e_{ij}(\pm e_{1,1}):i\ne j\}$, with $\sigma$ the cyclic shift $e_l\mapsto e_{l+1}$. Its elements map $P_a^3$, where $P_a=\mathrm{span}(e_1,\dots,e_a)$, into $P_{a+1}^3$. So the transvection $I+e_{(i,u),(j,v)}$ with $u>v$ has word length at least $u-v$, which is $k-1$ for $u=k$ and $v=1$. On the other hand, suppose the elements $e_{ij}(\pm P_\pi)$, for $\pi$ in an expanding symmetric generating set of $\Sym(k)$ with $P_\pi$ the permutation matrix, and $e_{ij}(\pm e_{1,1})$ are added to Kassabov's generators. Then the Cayley graphs remain expanders, and single-entry transvections have word length $O(\log k)$: conjugate $e_{13}(e_{1,1})$ by products of the elements $\mathrm{diag}(P_\pi,P_\pi^{-1},1)$ and $\mathrm{diag}(1,P_\pi^{-1},P_\pi)$, which are words of bounded length, and use the Weyl elements and commutators for the other positions. So the proof of Theorem~\ref{thm:B} gives $\gamma_\Had=O_p(\log N(\log\log N)^2)$ for these generating sets.

\begin{question}\label{q:bounded}
Let $k\ge3$ and $p$ be fixed. What is the order of $\gamma_\Had$ for the generating sets $S_f$ of Theorem~\ref{thm:D}? Is there a bounded generating set of $\SL_k(\F_{p^M})$, $M\to\infty$, for which $\gamma_\Had=(\log N)^{1+o(1)}$? By Proposition~\ref{prop:E}, the method of this paper does not give this.
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.


\begin{thebibliography}{EMN25}

\bibitem[Bou85]{Bou85} J.~Bourgain, \emph{On Lipschitz embedding of finite metric spaces in Hilbert space}, Israel J. Math. \textbf{52} (1985), no.~1--2, 46--52.

\bibitem[BH99]{BH99} M.~R. Bridson and A.~Haefliger, \emph{Metric spaces of non-positive curvature}, Grundlehren der mathematischen Wissenschaften, vol.~319, Springer, Berlin, 1999.

\bibitem[BHV08]{BHV08} B.~Bekka, P.~de la Harpe, and A.~Valette, \emph{Kazhdan's property (T)}, New Mathematical Monographs, vol.~11, Cambridge University Press, Cambridge, 2008.

\bibitem[BN08]{BN08} I.~D. Berg and I.~G. Nikolaev, \emph{Quasilinearization and curvature of Aleksandrov spaces}, Geom. Dedicata \textbf{133} (2008), 195--218.

\bibitem[Car72]{Car72} R.~W. Carter, \emph{Simple groups of Lie type}, Pure and Applied Mathematics, vol.~28, John Wiley \& Sons, London, 1972.

\bibitem[DSC93]{DSC93} P.~Diaconis and L.~Saloff-Coste, \emph{Comparison theorems for reversible Markov chains}, Ann. Appl. Probab. \textbf{3} (1993), no.~3, 696--730.

\bibitem[EMN19]{EMN19} A.~Eskenazis, M.~Mendel, and A.~Naor, \emph{Nonpositive curvature is not coarsely universal}, Invent. Math. \textbf{217} (2019), no.~3, 833--886.

\bibitem[EMN25]{EMN25} A.~Eskenazis, M.~Mendel, and A.~Naor, \emph{An optimal algorithm for average distance in typical regular graphs}, arXiv:2510.18722, 2025.

\bibitem[Enf69]{Enf69} P.~Enflo, \emph{On the nonexistence of uniform homeomorphisms between $L_p$-spaces}, Ark. Mat. \textbf{8} (1969), 103--105.

\bibitem[GK04]{GK04} E.~Guentner and J.~Kaminker, \emph{Exactness and uniform embeddability of discrete groups}, J. London Math. Soc. (2) \textbf{70} (2004), no.~3, 703--718.

\bibitem[GM25]{GM25} S.~M. Garge and D.~H. Makadiya, \emph{Triangular and unitriangular factorization of twisted Chevalley groups}, arXiv:2505.20224, 2025.

\bibitem[Gro03]{Gro03} M.~Gromov, \emph{Random walk in random groups}, Geom. Funct. Anal. \textbf{13} (2003), no.~1, 73--146.

\bibitem[HLW06]{HLW06} S.~Hoory, N.~Linial, and A.~Wigderson, \emph{Expander graphs and their applications}, Bull. Amer. Math. Soc. (N.S.) \textbf{43} (2006), no.~4, 439--561.

\bibitem[Kas07a]{Kas07lat} M.~Kassabov, \emph{Universal lattices and unbounded rank expanders}, Invent. Math. \textbf{170} (2007), no.~2, 297--326.

\bibitem[Kas07b]{Kas07sym} M.~Kassabov, \emph{Symmetric groups and expander graphs}, Invent. Math. \textbf{170} (2007), no.~2, 327--354.

\bibitem[KLN06]{KLN06} M.~Kassabov, A.~Lubotzky, and N.~Nikolov, \emph{Finite simple groups as expanders}, Proc. Natl. Acad. Sci. USA \textbf{103} (2006), no.~16, 6116--6119.

\bibitem[KN06]{KN06} S.~Khot and A.~Naor, \emph{Nonembeddability theorems via Fourier analysis}, Math. Ann. \textbf{334} (2006), no.~4, 821--852.

\bibitem[Kon12]{Kon12} T.~Kondo, \emph{CAT(0) spaces and expanders}, Math. Z. \textbf{271} (2012), no.~1--2, 343--355.

\bibitem[Kra25]{Kra25} C.~Kravaris, \emph{$L_1$ and $L_2$ embeddings of the symmetric group}, arXiv:2512.09226.

\bibitem[Lub94]{Lub94} A.~Lubotzky, \emph{Discrete groups, expanding graphs and invariant measures}, Progress in Mathematics, vol.~125, Birkh\"auser, Basel, 1994.

\bibitem[MN07]{MN07} M.~Mendel and A.~Naor, \emph{Scaled Enflo type is equivalent to Rademacher type}, Bull. Lond. Math. Soc. \textbf{39} (2007), no.~3, 493--498.

\bibitem[MN08]{MN08} M.~Mendel and A.~Naor, \emph{Metric cotype}, Ann. of Math. (2) \textbf{168} (2008), no.~1, 247--298.

\bibitem[MN13]{MN13} M.~Mendel and A.~Naor, \emph{Spectral calculus and Lipschitz extension for barycentric metric spaces}, Anal. Geom. Metr. Spaces \textbf{1} (2013), 163--199.

\bibitem[MN14]{MN14} M.~Mendel and A.~Naor, \emph{Nonlinear spectral calculus and super-expanders}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{119} (2014), 1--95.

\bibitem[MN15]{MN15} M.~Mendel and A.~Naor, \emph{Expanders with respect to Hadamard spaces and random graphs}, Duke Math. J. \textbf{164} (2015), no.~8, 1471--1548.

\bibitem[Nao14]{Nao14} A.~Naor, \emph{Comparison of metric spectral gaps}, Anal. Geom. Metr. Spaces \textbf{2} (2014), 1--52.

\bibitem[Nik07]{Nik07} N.~Nikolov, \emph{A product decomposition for the classical quasisimple groups}, J. Group Theory \textbf{10} (2007), no.~1, 43--53.

\bibitem[RVW02]{RVW02} O.~Reingold, S.~Vadhan, and A.~Wigderson, \emph{Entropy waves, the zig-zag graph product, and new constant-degree expanders}, Ann. of Math. (2) \textbf{155} (2002), no.~1, 157--187.

\bibitem[Sat09]{Sat09} T.~Sato, \emph{An alternative proof of Berg and Nikolaev's characterization of CAT(0)-spaces via quadrilateral inequality}, Arch. Math. (Basel) \textbf{93} (2009), no.~5, 487--490.

\bibitem[Smo13]{Smo13} A.~Smolensky, \emph{Unitriangular factorization of twisted Chevalley groups}, Internat. J. Algebra Comput. \textbf{23} (2013), no.~6, 1497--1502.

\bibitem[Ste68]{Ste68} R.~Steinberg, \emph{Lectures on Chevalley groups}, Yale University, New Haven, 1968; reprinted as University Lecture Series, vol.~66, Amer. Math. Soc., Providence, RI, 2016.

\bibitem[Tom26]{Tom26} T.~S. Tomar, \emph{A residually finite Kazhdan group with fixed points on finite-dimensional CAT(0) spaces, and vector buildings as Hadamard targets}, Hexagon:2612.00227v5, 2026.

\bibitem[VSS11]{VSS11} N.~A. Vavilov, A.~V. Smolensky, and B.~Sury, \emph{Unitriangular factorizations of Chevalley groups}, Zap. Nauchn. Sem. POMI \textbf{388} (2011), 17--47; English transl., J. Math. Sci. (N.Y.) \textbf{183} (2012), no.~5, 584--599; arXiv:1107.5414.

\bibitem[WW26]{WW26} H.~Wang and P.~Wu, \emph{The nonexistence of Hadamard expanders}, Hexagon:2612.02768v1, 2026.

\end{thebibliography}
\end{document}